\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{tikz}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\definecolor{rust}{HTML}{99441E}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={Three Quadratic Fields Behind a Zero of Order 2048 Above 43},
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLIV}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\p}{\mathfrak p}
\newcommand{\q}{\mathfrak q}
\newcommand{\OO}{\mathcal O}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\vv}{\mathbf v}
\newcommand{\ttt}{\mathbf t}
\newcommand{\xx}{\mathbf x}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\mathcal H}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\ord}{ord}
\newcommand{\cubeview}[3]{%
\begin{tikzpicture}[x=1cm,y=1cm,baseline=(current bounding box.center),
  dot/.style={circle,fill=ink!65,inner sep=1.5pt},
  txt/.style={font=\scriptsize,inner sep=1pt,outer sep=3.4pt,fill=white}]
\coordinate (A) at (0,0);\coordinate (B) at (2.05,0);
\coordinate (C) at (3.10,.75);\coordinate (D) at (1.05,.75);
\coordinate (E) at (0,1.4);\coordinate (F) at (2.05,1.4);
\coordinate (G) at (3.10,2.15);\coordinate (H) at (1.05,2.15);
\draw[ink!50,densely dashed] (A)--(D)--(C) (D)--(H);
\draw[ink!75] (A)--(B)--(C)--(G)--(H)--(E)--cycle (E)--(F)--(G) (F)--(B);
\filldraw[fill=#2,fill opacity=.16,draw=#2,line width=.85pt]
 (#1)--(C)--(G)--(#3)--cycle;
\foreach \pt in {A,B,C,D,E,F,G,H} \node[dot] at (\pt) {};
\foreach \pt in {#1,C,G,#3} \node[draw=white,fill=#2,circle,inner sep=2.6pt] at (\pt) {};
\node[txt,left] at (A) {$---$}; \node[txt,below] at (B) {$+--$};
\node[txt,right] at (C) {$++-$}; \node[txt,below,xshift=5pt] at (D) {$-+-$};
\node[txt,left] at (E) {$--+$}; \node[txt,above,xshift=-6pt] at (F) {$+-+$};
\node[txt,right] at (G) {$+++$}; \node[txt,above] at (H) {$-++$};
\end{tikzpicture}}
\begin{document}
\title[Three quadratic fields above 43]{Three Quadratic Fields Behind a Zero\\ of Order 2048 Above 43}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-fourth paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
A sum over the ideal divisors of $(43)$ in a multiquadratic field has
a zero of order $2048$ at each primitive cube root of unity. Its multivariate
refinement has six squarefree monomials in its leading term, one for
each prime above $43$ in three quadratic subfields. Every test using
fewer than $2048$ of the $4096$ ideal exponents gives zero. Exactly
six sets of that size admit a nonzero test. A product over the labelled
coordinates extracts the same six monomials and gives a Walsh inversion
formula for the fields. Replacing the radicand $510510$ by $21$ in the
sign filter preserves every scalar coefficient but changes one
marked reading from $1$ to $2$.
\end{abstract}
\maketitle

\section{A cube and an ideal divisor sum}\label{sec:start}

\subsection*{What changes when 510510 is replaced by 21?}
The same Laurent polynomial can hide two different assignments of
signs to the $4096$ prime ideals above $43$. In the field generated by
the square roots of the first fourteen primes, let $e_2$ reverse only
the sign of $\sqrt{2}$. For each radicand $d$ in the table, record
a plus if $e_2$ fixes $\sqrt d$ and a minus if it negates $\sqrt d$.
The marked reading $M(e_2)$ counts the plus signs.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Radicands & Order at $\omega$ & Signs under $e_2$ & $M(e_2)$\\
\midrule
$(4641,24310,510510)$ & $2048$ & $(+,-,-)$ & $1$\\
$(4641,24310,21)$     & $2048$ & $(+,-,+)$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
Here $\omega$ is a primitive cube root of unity. The third sign changes
because $510510$ is even and $21$ is odd. In either row each of
the eight sign triples occurs at exactly $512$ prime positions.
Matching positions with equal triples preserves both the selection
rule and the total exponent of every divisor, hence every coefficient
of the scalar sum. Keeping the original labels lets us distinguish the
rows by a single reading, as Proposition~\ref{prop:walsh} shows.

The first row gives the three ideal norm conditions of this paper.
The second serves only as a comparison of sign filters. In
$\Q(\sqrt{21})$, the identity $(8+\sqrt{21})(8-\sqrt{21})=43$
makes both primes above $43$ principal (Section~\ref{sec:loss}).

\subsection*{The cube model}
Give each vertex $s\in\{\pm1\}^3$ of a cube a digit $v_s\in\{0,1,2\}$.
Keep a labelling if $\sum_s v_s s\ne0$ in $\F_3^3$. Fix a primitive
cube root $\omega$ and give each retained labelling weight
$\omega^{\sum_s v_s-8}$. For a set $I$ of four vertices, form the
difference of the total weights for even and odd $\sum_{s\in I}v_s$.
The difference is $-48$ on a face and zero on the other $64$ of the
$\binom84=70$ sets. Even an arbitrary function of the four digits
gives a zero weighted sum on every nonface.

\begin{center}
\begin{minipage}{.48\linewidth}\centering
\cubeview{B}{sea}{F}\\[3pt]
\small $s_1=+1$\qquad\textcolor{sea}{\bfseries $-48$}
\end{minipage}\hfill
\begin{minipage}{.48\linewidth}\centering
\cubeview{A}{rust}{E}\\[3pt]
\small $s_1=s_2$\qquad\textcolor{rust}{\bfseries $0$}
\end{minipage}
\end{center}
\smallskip
This teaching model puts one position at each vertex.
The arithmetic example puts $512$ prime ideals there. The two
examples have the same six faces, and the proof in
Section~\ref{sec:faces} treats both at once.

Let $p_j$ denote the $j$th prime and put
\[
 K_\ell=\Q(\sqrt{p_1},\ldots,\sqrt{p_\ell}),\qquad
 \Omega_\ell=\{\q\subset\OO_{K_\ell}:\q\text{ is a prime above }43\}.
\]
We use the full ring of integers. For $\ell\ge14$ the ramification
index and residue degree at $43$ both equal two. Thus
$g=|\Omega_\ell|=2^{\ell-2}$ and each integral ideal divisor of
$(43)$ occurs once as
\[
 J(\vv)=\prod_{\q\in\Omega_\ell}\q^{v_\q},
 \qquad  v_\q\in\{0,1,2\}.
\]
We use the three fields
\begin{equation}\label{eq:fields}
 F_i=\Q(\sqrt{d_i}),\qquad (d_1,d_2,d_3)=(4641,24310,510510).
\end{equation}
In each $F_i$ choose one prime $\p_i$ over $43$ and set
$\sigma_i(\q)=+1$ if $\q$ lies over $\p_i$, and $-1$ otherwise.
With $\sigma=(\sigma_1,\sigma_2,\sigma_3)$ define
\begin{equation}\label{eq:phase}
 c(\vv)=\sum_{\q}v_\q\sigma(\q)\in\F_3^3,\qquad
 h(\vv)=\sum_{\q}(v_\q-1),\qquad
 P_\ell(z)=\sum_{c(\vv)\ne0}z^{h(\vv)} .
\end{equation}
The condition selects a divisor when at least one of its three
relative ideal norms is nonprincipal. Section~\ref{sec:arith} proves
this interpretation and verifies the multiplicities of the signs.
Exchanging the primes of $F_i$ reverses $\sigma_i$ throughout and
preserves the selection.

For the rest of the paper a test on $I\subseteq\Omega_\ell$ means
any function of $(v_\q)_{\q\in I}$ with values in $\C$. Its reading is
\begin{equation}\label{eq:read}
 \LL(f)=\sum_{\vv} W(\vv)f(\vv),\qquad
 W(\vv)=\omega^{h(\vv)}\one_{\{c(\vv)\ne0\}} .
\end{equation}
All digits outside $I$ are summed over their full ranges. We call
$I$ \emph{detectable} if some such $f$ gives a nonzero reading.
The definition concerns the coordinates supplied to $f$. It fixes
both the selection and the phase in $W$.

\begin{thm}\label{thm:main}
At $\ell=14$ the minimum size of a detectable set is $2048$.
The six minimizers are
\[
 I_i^\pm=\{\q:\sigma_i(\q)=\pm1\},\qquad 1\le i\le3 .
\]
For real $t$ near zero,
\[
 P_{14}(\omega e^{\ii t})=-2\cdot3^{3070}t^{2048}+O(t^{2049}).
\]
Each minimizer supplies one sixth of the leading coefficient.
Given the marked action of the radical sign changes on the primes
and the readings in \eqref{eq:read}, one can recover the unordered
triple \eqref{eq:fields} without specifying the three fields in the
tests. The scalar Laurent polynomial alone fails to distinguish even
the three corresponding single-condition examples.
\end{thm}

The two parts of the argument use different finite groups.
The digits form a ternary vector space. Its characters identify
the six minimal sets. The sign changes form a binary vector space.
Its characters identify the fields from the relative positions of
the six sets. A single polynomial in labelled variables connects
the two calculations.

\subsection*{Relation to earlier work}
The restriction of Fourier coefficients under coordinate projection
is classical. Beder and Beder \cite[Lemma 5.2]{BB} give the identity
for complex class functions in their study of factorial designs.
The zero count used below is a specialization of the finite-torus
calculation of Jaramillo-Velez, L\'opez and Pitones
\cite[Proposition 4.4 in the preprint]{JLP}. We include short proofs
to keep track of the phase and the normalization.
Our use of these facts identifies the individual contributions to
a scalar zero and recovers the arithmetic labels from a specified
family of products. The recovery assumes access to the marked
prime positions. The arithmetic verification is separate.

\section{Three norm conditions at 43}\label{sec:arith}

\subsection{The primes and their sign changes}
The prime radicands are independent modulo rational squares. Thus
$G_\ell=\Gal(K_\ell/\Q)=\F_2^\ell$, with basis $e_p$ changing the
sign of $\sqrt p$. We encode a binary vector by the integer having
its first coordinate at the least significant bit. The character
with mask $m$ is $\chi_m(x)=(-1)^{m\cdot x}$. For $m\ne0$ its
kernel fixes $\Q(\sqrt{d(m)})$, where
$d(m)=\prod_{j:m_j=1}p_j$.

Over $\Q_{43}$ the square roots of the unit radicands generate
the unramified quadratic extension. Indeed square units lift by
Hensel's lemma, any two nonsquare units have square ratio, and $2$
is a nonsquare. Adjoining $\sqrt{43}$ adds a ramified quadratic
extension. The decomposition group $D_\ell$ is generated by
$e_{43}$ and the lift of residual Frobenius fixing $\sqrt{43}$,
\[
 b_\ell=\sum_{\substack{j\le\ell,\ p_j\ne43\\
                      (\frac{p_j}{43})=-1}}e_{p_j}.
\]
These facts also give $e=f=2$ and $g=2^{\ell-2}$ as used in
Section~\ref{sec:start}. We use the usual decomposition group and
ideal norm conventions of \cite[Chs.~3 and 8]{Milne}. The quotient
$B_\ell=G_\ell/D_\ell$ acts simply transitively on $\Omega_\ell$.
Marking the action means retaining the permutations attached to
the named radicals. One may choose any origin in $\Omega_\ell$.
At level $14$ Euler's criterion gives
\begin{equation}\label{eq:mask}
 b_{14}=e_2+e_3+e_5+e_7+e_{19}+e_{29}+e_{37}
 \qquad\text{(mask $2703$)} .
\end{equation}

The masks of the fields \eqref{eq:fields} are $106,117,127$.
Each annihilates $D_\ell$, so $43$ splits in each field. They
are independent over $\F_2$, since the first two are distinct
and nonzero and their sum has mask $31$. Write $\chi_i$ for
the three induced characters of $B_\ell$. Contraction gives
\begin{equation}\label{eq:action}
 \sigma_i(\tau\q)=\chi_i(\tau)\sigma_i(\q).
\end{equation}
The map $\tau\mapsto(\chi_1(\tau),\chi_2(\tau),\chi_3(\tau))$
is onto. Each of the eight sign triples occurs $g/8$ times.

\subsection{A short ideal-class certificate}
All classes below are ordinary ideal classes. For each row of the
table take $\p=(43,\sqrt d-r)$, $\varepsilon=u+v\sqrt d$ and
$\alpha=A+B\sqrt d$. The last three columns are used in the proof.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$d$ & $r$ & $(u,v)$ & $(A,B)$ & $m$ & $j$ & $s$\\
\midrule
$4641$   & $13$ & $(545,8)$   & $(554,7)$      & 3 & 1 & 2\\
$24310$  & $31$ & $(1871,12)$ & $(82367,138)$  & 6 & 2 & 1\\
$510510$ & $10$ & $(1429,2)$  & $(102257,90)$  & 6 & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}

\begin{lem}\label{lem:certificate}
The orders of $[\p]$ are $3,6,6$, respectively. Each $[\p]^2$
has order three.
\end{lem}
\begin{proof}
In each row $u^2-dv^2=1$ and $A^2-dB^2=43^m$. Modulo $43$ we have
\[
 r^2\equiv d,\qquad A+Br\equiv0,\qquad A-Br\not\equiv0.
\]
Thus $(\alpha)=\p^m$. We show that $\p^j$ is nonprincipal.
A generator would have the form $\beta=(x+y\sqrt d)/s$ with
$x,y\in\Z$ and absolute norm $N=43^j$. The negative norm is
impossible modulo $3,11,3$, respectively, since $-s^2N$ is a
nonsquare modulo the indicated divisor of $d$.

Multiply $\beta$ by a power of the displayed unit to put the absolute
value at the first embedding in
$[\sqrt{N/\varepsilon},\sqrt{N\varepsilon})$. The conjugate has
absolute value in the closure of this interval. The embeddings have
the same sign. Bounding their difference gives
\[
 \frac{2|y|\sqrt d}{s}\le
 \sqrt N(\sqrt\varepsilon-1/\sqrt\varepsilon),\qquad
 y^2\le\frac{s^2 N(u-1)}{2d}.
\]
Hence $|y|\le3,8,1$, respectively. Reducing $x^2=dy^2+s^2N$
modulo $8$ forces $y$ even in all three rows. In the second row
reduction modulo $3$ also gives $3\mid y$. The remaining nonzero
possibilities $|y|=2,6$ in the first two rows give nonsquares, since
\[
 136^2<18736<137^2,\qquad 936^2<877009<937^2 .
\]
At $y=0$ only the last two rows give candidates, each up to sign equal to $43$, which
generates $\p\overline{\p}$.
Finally, in these last two fields an element of absolute norm
$43^3$ would give $x^2\equiv\pm43^3\bmod 5$, also impossible.
This excludes the remaining proper divisor of $6$.
\end{proof}

Since the relative residue degree over $F_i$ is two, we obtain
\begin{equation}\label{eq:idealnorm}
 [N_{K_\ell/F_i}J(\vv)]
   =\big([\p_i]^2\big)^{\sum_\q \sigma_i(\q)v_\q}.
\end{equation}
Here $[\overline{\p}_i]=[\p_i]^{-1}$. This proves the interpretation
of \eqref{eq:phase}. The eight sign vectors span $\F_3^3$ by taking
differences at one sign. The map $c$ is therefore onto, and
$P_\ell(1)=26\cdot3^{g-3}$. Every selected ideal is nonprincipal.
A zero vector $c(\vv)$ certifies only the three principal norms.
We make no assumption that these norms detect the entire odd part
of $\Cl(\OO_{K_\ell})$.

\section{The six terms of minimum degree}\label{sec:faces}

Let $\Omega$ be any finite set with a map $\sigma$ to the sign cube
having $n\ge1$ positions of each type. Put $g=8n$ and $k=4n$.
Use \eqref{eq:phase} and \eqref{eq:read} with this $\Omega$, and
write $P$ for the resulting Laurent polynomial. Define
\[
 \HH(\xx)=\sum_{i=1}^3\sum_{\eta=\pm1}
              \prod_{\q\in I_i^\eta}x_\q .
\]
This polynomial records the six faces with their full sets of
positions. Its value at the all-ones vector is six.

\subsection{Marginal sums}
For $a\in\F_3^3$ let $\lambda_a(\q)=1+a\cdot\sigma(\q)$ in $\F_3$
and $S_a=\supp\lambda_a$. With $\gamma_0=26$ and
$\gamma_a=-1$ for $a\ne0$, character orthogonality gives
\begin{equation}\label{eq:expand}
 W(\vv)=\frac{\omega^{-g}}{27}
          \sum_{a\in\F_3^3}\gamma_a\omega^{\lambda_a\cdot\vv}.
\end{equation}
Indeed the average of $\omega^{a\cdot c(\vv)}$ over $a$ is the
indicator of $c(\vv)=0$. The translation by the all-ones vector in
$\lambda_a$ comes from the prescribed cubic phase.

\begin{prop}\label{prop:support}
A set $I$ is detectable exactly when it contains some $S_a$.
The least possible size is $k$ and the only sets attaining it are
$I_i^\pm$. On each of them
\begin{equation}\label{eq:marg}
 \LL(f)=-3^{k-3}\omega^{-g}
      \sum_{\vv_I\in\{0,1,2\}^I} f(\vv_I)\omega^{2\sum_{\q\in I}v_\q}.
\end{equation}
\end{prop}
\begin{proof}
Summing over an omitted digit kills the term indexed by $a$ unless
$\lambda_a$ vanishes there. Surviving terms acquire the common
factor $3^{g-|I|}$. Their restricted frequencies are distinct,
since both vanish off $I$ in any proposed collision and the sign
vectors span $\F_3^3$. They are therefore linearly independent.
A surviving frequency can be isolated with its conjugate character
as test.

For uniform $s\in\{\pm1\}^3$ and $r=\wt(a)$, the expectation of
$\omega^{a\cdot s}$ is $(-1/2)^r$. The probabilities of $a\cdot s=1$
and $a\cdot s=-1$ coincide. Thus the proportions of coordinates with
$\lambda_a=0$ and $\lambda_a=1$ are respectively
\[
 \frac{1-(-1/2)^r}{3},\qquad \frac{1+2(-1/2)^r}{3}.
\]
Equivalently one can count zeros of $x_0+\sum a_ix_i$ on
$(\F_3^\times)^4$ and divide by two to set $x_0=1$
\cite[Prop.~4.4]{JLP}. The case $a=0$ is immediate.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$r$ & Number of $a$ & Fraction at $0$ & Fraction at $1$ & $|S_a|$\\
\midrule
0 & 1 & $0$   & $1$   & $g$\\
1 & 6 & $1/2$ & $0$   & $g/2$\\
2 & 12 & $1/4$ & $1/2$ & $3g/4$\\
3 & 8 & $3/8$ & $1/4$ & $5g/8$\\
\bottomrule
\end{tabular}
\end{center}
For $a=\eta e_i$ in ternary coordinates the frequency is two on
$I_i^\eta$ and zero elsewhere. These six supports are distinct.
Only one character survives on each, which proves \eqref{eq:marg}.
\end{proof}

Formula \eqref{eq:marg} gives the precise quantifier at equality.
The constant test still vanishes. Even a test using every digit
of $I$, such as $\omega^{2\sum_I v_\q}$, can vanish.
The test $\omega^{\sum_I v_\q}$ gives $-3^{g-3}\omega^{-g}$.
In coding terms the threshold is the least Hamming weight in
$\one+\operatorname{row}_{\F_3}(\sigma)$, with the sign vectors
as columns of a three-row matrix. Removing the phase changes
the calculation. For example, after centring the selector
$\one_{\{c\ne0\}}$, the minimum supports instead have the form
$\{\sigma_i=\pm\sigma_j\}$ for $i\ne j$, by the same table applied
to $\lambda_a-1$.

\subsection{One polynomial, two measurements}
Introduce independent variables at the positions and define
\[
 \PP(\ttt)=\sum_{\vv}W(\vv)
     \exp\!\left(\ii\sum_\q (v_\q-1)t_\q\right),\qquad
 R(\xx)=3^{-g}\LL\!\left(\prod_{\q\in\Omega}
                             (1+x_\q\omega^{v_\q})\right).
\]
Write $[\PP]_j$ for the homogeneous Taylor term of degree $j$
at the origin.
\begin{thm}\label{thm:jet}
The initial term of $\PP$ and the full polynomial $R$ satisfy
\begin{equation}\label{eq:bridge}
 [\PP]_j=0\quad(j<k),\qquad
 [\PP]_k=-3^{3k/2-3}\HH(\ttt),\qquad
 R(\xx)=-\frac{\omega^{-g}}{27}\HH(\xx).
\end{equation}
\end{thm}
\begin{proof}
Each Taylor monomial of degree $j$ uses at most $j$ digits.
At degree $k$ every surviving monomial must be squarefree and its
support must be a face. Its coefficient by \eqref{eq:marg} is
\[
 -3^{k-3}\omega^{-g}
       \left(\ii\sum_{v=0}^2 (v-1)\omega^{2v}\right)^k
 =-3^{k-3}\omega^{-g}\big(\ii(\omega-1)\big)^k
 =-3^{3k/2-3}.
\]
Here $(\ii(\omega-1))^2=3\omega$ and $g=2k$. The factor $1/k!$
in the exponential cancels the permutations of the $k$ distinct
positions.

For $R$ each digit contributes to \eqref{eq:expand} the factor
\[
 \frac13\sum_{v=0}^2\omega^{\lambda v}(1+x_\q\omega^v)
 =
 \begin{cases}
 1&\lambda=0,\\
 0&\lambda=1,\\
 x_\q&\lambda=2 .
 \end{cases}
\]
The fourth column of the table shows that exactly the six weight-one
characters avoid frequency one everywhere. Their coefficients in
\eqref{eq:expand} give the last identity.
\end{proof}

Setting all $t_\q=t$ gives
\begin{equation}\label{eq:diag}
 P(\omega e^{\ii t})=-6\cdot3^{3k/2-3}t^k+O(t^{k+1}).
\end{equation}
The parameter change has nonzero derivative at $0$. The order
as a Laurent polynomial at $\omega$ is therefore exactly $k$.
For $k=2048$ each of the six monomials contributes $-3^{3069}$
on the diagonal. A direction with some coordinates zero keeps
only the faces avoiding those positions.

\subsection{Parity and a three-point difference}
Let $\rho(v)=(-1)^v$ and $(b(0),b(1),b(2))=(1,-2,1)$.
Write $b_I$ and $\rho_I$ for their products on $I$. On a minimal
detectable set,
\begin{equation}\label{eq:parity}
 \LL(b_I)=-3^{g-3},\qquad
 \LL(\rho_I)=-\frac{6^k}{27}.
\end{equation}
Indeed $\sum b(v)\omega^{2v}=-3\omega^2$ and $k$ is even.
In the product expansion of $\rho=1/3+2b/3$, every term missing a
factor $b$ vanishes by Proposition~\ref{prop:support}. This proves
the parity claim for the cube, where $k=4$.

For the uniform law on three digits, $b/\sqrt2$ is the unit Haar
contrast for the split $\{0,2\}\mid\{1\}$. On the grid
$0,1/2,1$ the midpoint interpolation residual is
$f_1-(f_0+f_2)/2$. Its weights are $-b/2$. Applying this residual
in all $k$ directions to the marginal of $W$ gives
$-3^{g-3}/2^k$. For the arithmetic fields, writing
$S_I=\sum_{\q\in I}v_\q$ for one branch over $\p$,
\[
 \ord_{\p}N_{K_\ell/F}J=2S_I,\qquad
 \rho_I=\ii^{\,\ord_{\p}N_{K_\ell/F}J}.
\]
The tensor $b_I$ itself depends on more than $S_I$. Two digits
$(0,2)$ and $(1,1)$ give equal sums but products $1$ and $4$.

\section{Recovering the fields from the marked action}\label{sec:recover}

Suppose the permutations of $\Omega_\ell$ induced by the individual
radical sign changes are known. The unknowns are three independent
characters of $B=B_\ell$ used to construct the signs, up to permutation
and the choice of a branch in each field. Access to a reading means
that one can specify a test in \eqref{eq:read} and obtain its exact
complex value. Neither the three characters nor any $c(\vv)$ need be
supplied as separate answers.

\subsection{A direct search}
Every nontrivial character $\chi$ of $B$ cuts the positions into the
two cosets of its kernel after a choice of origin. Its lift to
$G_\ell$ defines a quadratic field in which $43$ splits, and every
such quadratic subfield arises this way. The stabilizer in $B$
of either half is $\ker\chi$, so distinct characters give distinct
unordered partitions. Average the two readings of $\rho_I$ for this
partition. Equations \eqref{eq:marg} and \eqref{eq:parity} give
$-6^k/27$ precisely for the three participating characters and zero
otherwise. At level $14$ there are $4095$ characters to test.

\subsection{An inversion using relative sign changes}
Fix $\q_0$ and let $\xx^{(\tau)}$ have value zero at $\q_0$ and
$\tau\q_0$, and one elsewhere. A repeated position is set to zero
once. Define
\[
 M(\tau)=-27\omega^g R(\xx^{(\tau)}) .
\]
\begin{prop}\label{prop:walsh}
For each $\tau\in B$ one has
\begin{equation}\label{eq:walsh}
 M(\tau)=\#\{i:\chi_i(\tau)=1\},\qquad
 \frac{1}{|B|}\sum_{\tau\in B}(2M(\tau)-3)\chi(\tau)
 =\begin{cases}
 1&\chi\in\{\chi_1,\chi_2,\chi_3\},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
\end{prop}
\begin{proof}
By \eqref{eq:bridge}, $M$ counts faces containing neither marked
position. For a given $i$, one face avoids both positions precisely
when they have the same $i$th sign. Equation \eqref{eq:action}
identifies this event with $\chi_i(\tau)=1$, independently of the
origin. Thus $2M-3=\chi_1+\chi_2+\chi_3$. Walsh orthogonality proves
the second identity.
\end{proof}

Only two entries of $\xx$ are changed. At every other position
the factor $1+\omega^{v_\q}$ remains in the test. Combined with
$\omega^{v_\q}$ from the phase, its three values are $(2,-1,-1)$.
For distinct marked positions the test uses $g-2$ digits.
The product on the other positions is essential. In particular
\eqref{eq:walsh} is compatible with the $g/2$ lower bound.

At level $14$, $M$ takes the values $0,1,2,3$ with multiplicities
$512,1536,1536,512$. Every independent triple has this histogram.
The assignment of values to the named sign changes supplies the
information needed by the Walsh transform. In the basis below the
three nonzero Walsh indices are $53,58,63$. Lifting them to
$G_{14}$ gives the three masks in Section~\ref{sec:arith}.
The fixed fields of the lifted kernels give \eqref{eq:fields}.

\subsection{A transcript of sixteen evaluations}\label{sec:16}
Take the basis of $B_{14}$ given by the sign changes at
\[
 3,\ 5,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23,\ 29,\ 31,\ 37,\ 41
\]
in this order. These give a basis because $e_{43}=0$ in the
quotient and \eqref{eq:mask} eliminates $e_2$. Each basis element
has an unknown column in $\F_2^3$, with a one in row $i$ if
$\chi_i$ is negative there. The function $w=3-M$ gives the Hamming
weight of the column, and $w(e_p+e_q)$ gives a distance.
Our twelve basis evaluations give
\begin{equation}\label{eq:basis}
 (2,2,2,2,3,3,0,0,0,0,0,0).
\end{equation}
A weight-two column is determined by the row of its zero. Compare
each such column with the first representative, then with a second
representative if needed. The first two distinct representatives
fix two row names. Any remaining type is then determined.
The four comparisons in order are
\[
\begin{array}{c|rrrr}
 (p,q)&(3,5)&(3,7)&(3,11)&(5,11)\\ \hline
 w(e_p+e_q)&2&0&2&0 .
\end{array}
\]
Thus the columns for $3,7$ agree and those for $5,11$ agree.
Up to a row permutation we may assign them $101$ and $011$,
respectively. The columns at $13,17$ are $111$, and all later
columns in the basis are zero. In the quotient,
\[
 e_2=e_3+e_5+e_7+e_{19}+e_{29}+e_{37}.
\]
This recovers the column $011$ at $2$. With a zero at $43$ the
three rows now read $106,117,127$ as masks.

The transcript counts exact evaluations of the product reading for
this instance. Its cost excludes the formation of each sum over
ideal divisors. General sparse Walsh
algorithms likewise specify access to the sampled vector
\cite{CI}. A counting argument limits the scope of the transcript.

\begin{prop}\label{prop:bound}
Suppose every unordered triple of independent characters of
$\F_2^{12}$ is allowed, with access only to the values of $M$.
Any deterministic algorithm identifying every triple requires
at least $22$ evaluations in the worst case.
\end{prop}
\begin{proof}
Fix a nontrivial product character $\psi=\chi_1\chi_2\chi_3$.
In additive notation on the dual, choose the first vector outside
the span of $\psi$ and the second outside the span of $\psi$ and
the first. The third is forced. Dividing by the six orders gives
\[
 (4096-2)(4096-4)/6=2\,792\,108>2^{21}
\]
triples, distinct as functions by \eqref{eq:walsh}. Every question
at $\tau$ now has at most two answers, since
$(-1)^{3-M(\tau)}=\psi(\tau)$. A binary decision tree of depth $21$
has too few leaves.
\end{proof}
The enlarged family includes sign triples without a norm
interpretation. This lower bound makes no optimality assertion
for the specific arithmetic input.

\section{Information lost by scalar summation}\label{sec:loss}
\subsection{Three arithmetic controls}
Keep just the $i$th norm condition in \eqref{eq:phase}, selecting
$c_i(\vv)\ne0$, and call the scalar polynomial $P^{(i)}$.
Each sign occurs $g/2$ times. A relabelling of the positions matches
any two columns and preserves $h$. Thus $P^{(1)}=P^{(2)}=P^{(3)}$
as Laurent polynomials. This equality survives evaluation, scalar
Fourier analysis and products over roots of a given phase.

Let $\LL_i$ denote the corresponding reading. Repeating
\eqref{eq:expand} with one ternary equation changes the nonconstant
coefficient from $-1/27$ to $-1/3$. Consequently
\begin{equation}\label{eq:control}
 \LL_i(\rho_{I_j^\pm})=
 \begin{cases}
 -6^k/3&i=j,\\
 0&i\ne j .
 \end{cases}
\end{equation}
All three controls use the ideal certificates of
Lemma~\ref{lem:certificate}. No function of the scalar polynomial
can return this marked answer on all three inputs.

For the opening comparison, $510510=24310\cdot21$ gives the
replacement of mask $127$ by $10=117\mathbin{\oplus}127$, where
$\oplus$ is binary addition. The sign triple becomes $(s_1,s_2,s_2s_3)$
with consistent choices of orientation. This permutes the eight
types, so the scalar polynomial is unchanged. At the sign change
$e_2$ the value of $M$ changes from one to two. In $\Q(\sqrt{21})$ the elements $8\pm\sqrt{21}$ each have
norm $43$ and hence generate prime ideals. These ideals are distinct,
since a common prime would divide both $43$ and their sum $16$.
Thus both primes over $43$ are principal. The new column is a valid
sign label but has no order-three certificate. The inversion identifies which labels
entered the sum. Its output alone entails no ideal-class assertion.

\subsection{The scalar norm from ninth to third roots}
For comparison, a scalar product over lifts can be nonzero even
at the cubic zero. Write $x=x(z)=1+z+z^{-1}$ and
$V=x(\omega z)x(\omega^2 z)=x(x-3)$. Applying the character
expansion to $P$ before evaluation at $\omega$ gives
\begin{equation}\label{eq:scalar}
 27P(z)=26x^{2k}-6V^k-12x^k V^{k/2}-8x^{k/2}V^{3k/4}.
\end{equation}
Indeed, the opposite sign types pair off. A pair with
$a\cdot\sigma=0$ contributes $x^2$ and every other pair contributes
$V$. The counts follow from the fourth column of the table in
Section~\ref{sec:faces}. This formula gives a scalar check of
\eqref{eq:diag}, since $x(\omega e^{\ii t})$ has first derivative
$\pm\sqrt3$ at zero.

\newpage
\begin{prop}\label{prop:norm}
At level $14$ the rational number
\[
 \mathcal N=\prod_{y^3=\omega}
             \frac{P_{14}(y)}{2-y-y^{-1}}
\]
is nonzero and $v_3(\mathcal N)=4092$, with $v_3(3)=1$.
\end{prop}
\begin{proof}
The three values $x=1+y+y^{-1}$ are the distinct roots of
$x^3-3x^2+3=0$. Indeed $y^3+y^{-3}=-1$, and inverse ninth roots
belong to the opposite cubic fibre. This cubic is Eisenstein at
$3$, and the product is the norm from $\Q(x)$. Normalize the
valuation there by $\nu(x)=1$, so $\nu(3)=3$. Total ramification
and residue degree one give $v_3(N_{\Q(x)/\Q}\beta)=\nu(\beta)$
for nonzero $\beta$.

Put $u=3/x$ and $\delta=1-(1-u)^{k/4}$. Since $k/4=512$,
$\nu(\delta)=\nu(u)=2$. Dividing \eqref{eq:scalar} by $x^{2k}$
and expanding in $\delta$ gives
\[
 \frac{27P_{14}(y)}{x^{2k}}
 =72\delta-72\delta^2+32\delta^3-6\delta^4 .
\]
The valuations of the four terms are $8,10,6,11$, respectively.
The minimum is unique. Thus $\nu(P_{14}(y))=4096+6-9=4093$,
and the denominator $3-x$ has valuation one.
\end{proof}

This nonzero product and the zero $P_{14}(\omega)$ both depend
only on the scalar polynomial. In particular the substitution of
mask $10$ above preserves both. Together,
Proposition~\ref{prop:support}, Theorem~\ref{thm:jet},
Proposition~\ref{prop:walsh} and \eqref{eq:control} prove
Theorem~\ref{thm:main}.

\section{Compatible tests at higher levels}\label{sec:tower}

For $\ell\ge14$ the next radical is a unit at $43$ and its square
root already lies in the local field. Each prime splits into two
with the same inherited signs. Extension of ideals copies each
digit, doubling $S_I$, $h$ and $c$ for the corresponding lifted
half. Multiplication by two preserves the nonzero selection in
$\F_3^3$, while ordinary parity becomes constant on the image.
Put $r=\ell-14$, $b_r=2^{r+1}$ and define the unnormalized Haar
difference on residue classes by
\[
 H_r(S)=\one_{\{S\equiv0\pmod{b_r}\}}
       -\one_{\{S\equiv2^r\pmod{b_r}\}}.
\]
It satisfies $H_0(S)=(-1)^S$ and $H_{r+1}(2S)=H_r(S)$.

\begin{prop}\label{prop:tower}
At each level $\ell\ge14$, for $|I|=k$ the reading
$\LL(H_r(S_I))$ is a strictly negative integer on the six
specified halves and zero on every other set of that size.
\end{prop}
\begin{proof}
The mean of $X^S$ over primitive $b_r$-th roots $X$ equals $H_r(S)$
by summing over the odd exponents. On a specified half,
\eqref{eq:marg} and $g=2k$ give
\[
 \LL(X^{S_I})=-3^{k-3}(\omega+X+\omega^2X^2)^k
 =-3^{k-3}X^k\big(1+2\operatorname{Re}(\omega^2 X)\big)^k .
\]
Here $b_r\mid k$. The real factor vanishes only for $X=1$ or
$X=\omega^2$, both excluded. Since $k$ is even, every term in
the average is strictly negative. The result lies in $\Z[\omega]$
by the original sum and is real, hence integral. All remaining
sets are excluded by Proposition~\ref{prop:support}.
\end{proof}

The compatibility concerns extended ideals. With alternating cubic
phases $\omega_r=\omega^{(-1)^r}$, one also has
$\omega_{r+1}^{2h}=\omega_r^h$. These two identities give agreement
term by term on the image. The new sum runs over additional divisors
whose paired digits can differ.

\newpage
\subsection*{Exact checks}
The accompanying program \texttt{verify44.py} uses only integer
arithmetic. It enumerates all $3^8$ cube labellings and tests
the whole marginal on each four-element set. For the arithmetic
instance it checks the norm certificates, all ternary frequencies,
the binary characters, the query transcript and the controls.
It also computes $\mathcal N$ by a multiplication determinant.
For the last proposition, it groups digits of each sign type by
their total modulo $3b_r$ and accumulates counts by the three
residues $c$, the total modulo three and $S_I$ modulo $b_r$.
This count uses no Fourier support test. It agrees as a signed
integer with the root average at all three levels below.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Level $\ell$ & $k$ & $b_r$ & Reading mod $1009$ & Reading mod $65537$\\
\midrule
14 & 2048 & 2 & 901 & 63110\\
15 & 4096 & 4 & 995 & 31462\\
16 & 8192 & 8 & 29  & 56494\\
\bottomrule
\end{tabular}
\end{center}
All calculations in the proof use finite sums. In particular, the
level-by-level compatibility imposes no limiting hypothesis.

The program \texttt{control.py} constructs the matching permutation
in the opening example. It computes both marked readings directly
by summing over the $27$ possible residues of $c$, independently of
the Walsh formula. Run \texttt{python3 -I -B anc/run.py} from the
extracted source directory with Python 3.10 or later. The directory
\texttt{anc/} includes the programs, instructions and the recorded
output in \texttt{verification.txt}.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the comparison between the radicands 510510 and 21 to illustrate the role of prime ideal labels.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}